\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,tikz}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark,needspace}
\hypersetup{pdftitle={An optimal three-round protocol for the universal relation},
  pdfauthor={Obinna Okechukwu},
  pdfkeywords={universal relation, deterministic communication complexity, bounded-round protocols, Hamming spheres}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\B}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}

\newcommand{\U}{U}
\newcommand{\SRel}{S}
\newcommand{\CC}{\mathrm C}
\newcommand{\EQ}{\mathsf{EQ}}
\newcommand{\dist}{\operatorname{dist}}
\title{An optimal three-round protocol for the universal relation}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle

\begin{abstract}
The universal relation is a two-party communication problem in which Alice and Bob, given distinct binary strings of length $n$, must agree on a coordinate where their strings differ. Tardos and Zwick (1997) proved that at least $n+1$ bits are necessary for $n>2$, gave protocols using $n+2$ bits, and conjectured that their upper bound is tight for sufficiently large $n$. We give a protocol using $n+1$ bits for every $n\ge288$, in three messages of predetermined lengths, thereby disproving the conjecture. A partition into Hamming spheres and a covering of a small cyclic grid allow us to restrict two message alphabets simultaneously. When the players must explicitly report equality, the exact cost is $n+2$ for the same range. We also determine the cost with at most two messages, $n-1+\lceil\log_2 n\rceil$ for every $n\ge1$, and obtain a construction of depth-$n+2$ lookup formulas in which each data variable occurs once and positively.
\end{abstract}



\section{Introduction}

Let Alice and Bob hold binary strings $x,y$ of length $n$, with the promise that $x\ne y$. They must agree on an index $i$ for which $x_i\ne y_i$. This problem, the universal relation, contains the communication problem associated by Karchmer and Wigderson \cite{KW} to any nonconstant Boolean function on $n$ variables: in the latter problem the two inputs are further restricted to have opposite function values. Karchmer, Raz and Wigderson studied the relation and its compositions in their programme for circuit depth lower bounds \cite[\S6]{KRW}. It is therefore natural to ask how few bits the players must exchange when neither player has any such additional information.

Karchmer \cite{Kar} obtained a lower bound of $n-1$ and an upper bound of $n+\log^* n$, as reported by Tardos and Zwick \cite[\S1]{TZ}. Rudich and Tardos then gave an $(n+2)$-bit protocol. Tardos and Zwick \cite{TZ} improved the lower bound to $n+1$ for $n>2$ and presented several protocols costing $n+2$ bits, including the Rudich--Tardos protocol and a three-round protocol, HAM3, based on the Hamming code. They conjectured \cite[Conjecture~6.1]{TZ} that every protocol for the $n$-bit universal relation requires at least $n+2$ bits in the worst case for all sufficiently large $n$.\footnote{Meir \cite[Introduction]{Meir} and Koroth and Meir \cite[\S1.1.3]{KM} give the value $n+1$, citing Tardos and Zwick. Theorem~4.1 of \cite{TZ} establishes the lower bound $n+1$; the upper bound in that paper is $n+2$.}

We write $\U_n$ for the universal relation and $\CC(\U_n)$ for its deterministic communication complexity. The model is a binary protocol tree: at each internal node the designated player sends a bit, determined by that player's input and the preceding transcript. The output is a coordinate attached to the leaf, known to both players from the transcript. On equal inputs any coordinate is permitted. We write $\CC_r(\U_n)$ for the minimum depth of a protocol with at most $r$ messages, each consisting of consecutive bits sent by the same player. A fixed-length message schedule, in particular, determines in advance which player sends every bit. The cost is measured in bits, not messages, and includes all communication needed to agree on the coordinate.

\begin{theorem}\label{thm:main}
For every $n\ge288$,
\[
       \CC(\U_n)=\CC_3(\U_n)=n+1 .
\]
The bound is attained by a protocol with three messages of fixed lengths. On every input pair, equal or unequal, its transcript also determines Alice's bit at the reported coordinate.
\end{theorem}

To see how to save the bit, consider what is left unspecified after Alice sends a Hamming-sphere center for one block of her input. She still has to identify the coordinate at which her word differs from the center. Bob would like to send his entire word on another block, but he also needs to be able to announce disagreements that do not require sending this word. If Alice specifies the first three bits of her flip index and of her other block independently, restricting both alphabets costs too much. Instead, group each alphabet into eight equal classes and cover the product of the two class sets by eight rectangles, each involving three classes in each direction. Three bits suffice to specify a covering rectangle. Both alphabets are then reduced to three-eighths of their original sizes. The room thereby freed in Bob's alphabet is enough for the disagreement announcements, and the remaining possible flip indices fit into Alice's last message.

We will also determine the cost of communicating in two messages. For every $n\ge1$,
\[
         \CC_2(\U_n)=n-1+\lceil\log_2 n\rceil .
\]
Thus, in the range of Theorem~\ref{thm:main}, even with variable message lengths a third message is needed to attain the unrestricted bit optimum.

It is useful to distinguish the strong universal relation $\SRel_n$, in which the players may receive equal strings and must report a special symbol $\EQ$ precisely on equal pairs. The extra information in Theorem~\ref{thm:main} gives a one-bit test for equality. We prove that $\CC(\SRel_n)=n+2$ for $n\ge288$. This also gives a direct construction of lookup formulas of depth $n+2$ that read each data variable once, positively. The numerical depth bound for ordinary lookup formulas is known \cite{LV,L}; the protocol yields it with this restriction on the data occurrences.

Much subsequent work concerns multiple instances and compositions. For the direct sum of $m\ge4$ independent universal relations on $n$ bits, Meir \cite[Theorem~1]{MeirPre} proved a lower bound of $m(n-2\log m-8)$. Kozachinskiy \cite[Proposition~2]{Koz} improved this to $m(n-1)-1$ for $m$ instances; the players must agree on a differing coordinate in each of the $m$ pairs of distinct strings. Edmonds, Impagliazzo, Rudich and Sgall \cite[Theorem~1.2]{EIRS} and Håstad and Wigderson \cite[Theorems~1--2]{HW} obtained nearly additive lower bounds for iterated universal relations. Gavinsky, Meir, Weinstein and Wigderson \cite[Theorem~1.6]{GMWW} treated the composition of a Boolean function with the universal relation; Koroth and Meir \cite{KM} improved the bound. In the other order, Mihajlin and Smal \cite[Appendix~A]{MS} proved a lower bound for the universal relation composed with a suitable Boolean function. A preprint of Wu \cite[Theorem~1.5]{Wu} gives a lower bound of $m+n-O(\sqrt m)$ for a universal outer relation on $m$ bits and most inner functions on $n$ bits when $\log^2 n=o(m)$ and $m=o(n^2)$. Chukhin, Kulikov, Mihajlin and Smal \cite[Theorem~1.6]{CKMS} recently reported the improved lower bound $m+n-O(\log n)$ for almost every inner function, simultaneously for $m\le n^2$. A different recent preprint, by Ari and Mauricio Karchmer \cite[Theorem~1.1, Lemma~5.1]{KK}, gives a counterexample to near-additivity of formula depth under self-composition by using one message both to specify an outer discrepancy candidate and to restrict the subsequent inner game. An independent note by Claude \cite[Appendix~B]{ClaudeKRW}, also cited by the Karchmers, exhibits a depth saving under self-composition even for monotone functions, using $O(k)$ pairs that meet every sufficiently large rectangle in $[k]\times[k]$. These ways to share work between two tasks are related to our use of one message to restrict two alphabets. Neither counterexample settles the weak KRW conjecture; we study the exact cost of one universal relation.

Randomization and additional input promises lead to very different bounds. In the convention where only the final receiver needs to know the answer, Jowhari, Sağlam and Tardos \cite[\S4.1]{JST} gave randomized one-message and two-message protocols using $O(\log^2 n)$ and $O(\log n)$ bits, respectively, for constant error. The randomized one-message bound was sharpened to the optimal dependence on the error probability by Kapralov et al.\ \cite[Theorem~1]{KNPWWY}. With the common-output convention, Meir \cite[Theorems~3--4, \S3]{MeirRand} gives alternative proofs of the corresponding randomized two- and three-message upper bounds. His proof uses a deterministic two-message $O(\log n)$ protocol when the two inputs differ in exactly one coordinate. We impose no such promise and allow no error.

\section{A protocol from a rectangular cover}

Split a string of length $n$ into three consecutive blocks of lengths $p,a,b$, with $a=2^k$, $k\ge0$, and $b\ge1$. Index the middle coordinates by the vectors of $\B^k$. The first block, which may be empty, will be transmitted verbatim. We shall compress the middle block using the sphere representation employed by Tardos and Zwick \cite[\S2]{TZ}.

For $u=(u_j)_{j\in\B^k}\in\B^a$, put
\[
       \sigma(u)=\sum_{j\in\B^k}u_j j\quad\text{in }\B^k .
\]
If $i=\sigma(u)$ and $e_i$ denotes the word with a single $1$ at coordinate $i$, then
\[
       c=u+e_i,\qquad \sigma(c)=0 .
\]
Conversely, for every center $c$ with $\sigma(c)=0$, the syndrome of $c+e_i$ is $i$. The sets $\{c+e_i:i\in\B^k\}$ consequently partition $\B^a$. To specify $c$, it suffices to give its $a-k$ entries at indices other than the $k$ standard unit vectors of $\B^k$: the zero-syndrome equation determines those $k$ entries. The zero vector is itself one of the middle indices, so the representation has a flip even when the syndrome is zero.

The next lemma describes how to use a cover to restrict the unknown flip index and part of the last block. All logarithms in the paper are to base two.

\begin{lemma}[Rectangular-cover protocol]\label{lem:cover}
Let $n=p+a+b$, where $p\ge0$, $a=2^k$ and $b\ge q\ge1$ are integers. Suppose the product $\B^k\times\B^q$ has a cover by $M$ nonempty rectangles
\[
         I_t\times J_t,\qquad 1\le t\le M .
\]
If, for every $t$,
\begin{align}
 p+\binom a2+2^q+|J_t|\,2^{b-q}&\le 2^v,\label{eq:bobcap}\\
 |I_t|+b&\le 2^w,\label{eq:alicecap}
\end{align}
for nonnegative integers $v,w$, then there is a protocol for $\U_n$ with message lengths
\[
       p+a-k+\lceil\log M\rceil,\qquad v,\qquad w .
\]
At its end the public transcript determines Alice's bit at the output coordinate, including on equal inputs.
\end{lemma}

\begin{proof}
Write Alice's input as $(P,c+e_i,z)$ using the sphere representation, and Bob's input as $(P',u',z')$. For a suffix $z$, write $z_{[q]}$ for its first $q$ bits. Fix orders on all the alphabets below, including the rectangle names; choices among several possibilities are made by taking the first one in the order.

\smallskip
\noindent\emph{First message (Alice).}
Alice sends $P$, the $a-k$ free bits of $c$, and the name $t$ of a rectangle covering $(i,z_{[q]})$. The players now know $P,c,I_t,J_t$, and Bob knows that $i\in I_t$ and $z_{[q]}\in J_t$. There are $\lceil\log M\rceil$ bits available for the rectangle name.

\smallskip
\noindent\emph{Second message (Bob).}
Bob sends one symbol, from the first applicable row of the following table. Here $\dist$ is Hamming distance.
\begin{center}
\begin{tabular}{@{}p{.29\linewidth}p{.42\linewidth}r@{}}
\toprule
Condition & Symbol & Capacity\\
\midrule
$P'\ne P$ & A differing prefix coordinate & $p$\\[2pt]
$\dist(u',c)\ge2$ & An unordered pair of middle coordinates where $u'$ differs from $c$ & $\binom a2$\\[2pt]
$z'_{[q]}\notin J_t$ & The word $z'_{[q]}$ & $2^q$\\[2pt]
Otherwise & The entire word $z'$ & $|J_t|\,2^{b-q}$\\
\bottomrule
\end{tabular}
\end{center}
The four sets of symbols are disjoint. In the last row $z'_{[q]}\in J_t$, so there are only $|J_t|\,2^{b-q}$ possible words to encode. By \eqref{eq:bobcap}, the disjoint union of all four sets can be encoded in $v$ bits. In particular, the choice of row is part of the encoding, rather than a separate message.

\smallskip
\noindent\emph{Third message (Alice).}
If Bob sent a prefix coordinate, Alice sends a dummy symbol. If he sent two middle coordinates, she specifies one of them other than $i$ (one bit suffices). If he sent a word outside $J_t$, she gives a coordinate in the first $q$ suffix positions where her suffix differs from that word. Such a coordinate exists since her suffix begins with a word in $J_t$. Finally, if Bob sent his entire suffix, Alice specifies a suffix discrepancy if there is one, and sends her flip index $i$ otherwise. In this last case the reply alphabet is the disjoint union of the $b$ suffix coordinates and the $|I_t|$ possible middle indices. It fits in $w$ bits by \eqref{eq:alicecap}. The other reply alphabets have sizes $1,2,q$, which fit as well since $b\ge q$ and $I_t$ is nonempty. The reply code depends only on the already public row of the second message. We use exactly $w$ bits in each case.

The output coordinate is specified by Bob's first-row symbol, or by Alice's reply in the other rows. Coordinates within different blocks are interpreted in their original positions in the string. In the first row the prefix coordinate is a discrepancy, and in the second Alice agrees with the center at the chosen coordinate while Bob differs from the center there. The third row and the suffix-discrepancy part of the last row directly identify differing suffix bits.

It remains to check the last row when the suffixes are equal. The prefixes then agree as well, and $\dist(u',c)\le1$. If $u'_i$ differs from $c_i$, the single possible change of $u'$ from $c$ is at $i$; hence $u'=c+e_i$ and the inputs are equal. Otherwise $u'_i=c_i$ whereas Alice has bit $1-c_i$, giving a discrepancy at the reported flip index.

Alice's bit at the reported position is also public. It is read from the transmitted prefix in the first row, from $c$ in the second, and obtained by complementing Bob's transmitted bit in any suffix-discrepancy case. In the flip-index case it is $1-c_i$, whether or not the inputs are equal. This proves both assertions.
\end{proof}

\section{Eight rectangles and the bit budget}

A cover with the appropriate capacities can be constructed on $\Z/8\Z$. Set $T=\{0,1,2\}$ and define
\begin{equation}\label{eq:eight}
       R_t=(t+T)\times(3t+T),\qquad t\in\Z/8\Z .
\end{equation}
All additions are modulo eight. For a fixed first coordinate $r$, the rectangles that contain that row have names $r,r-1,r-2$. Their second-coordinate intervals begin at $3r,3r-3,3r-6$, respectively. The three intervals of length three form nine consecutive residues, and therefore cover the eight possible columns. This proves that \eqref{eq:eight} covers the whole grid.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.57cm,y=-.57cm, font=\small]
\foreach \r in {0,...,7}{
  \node at (-.48,\r+.5) {\r};
  \node at (\r+.5,-.45) {\r};
  \foreach \c in {0,...,7}{
    \pgfmathtruncatemacro{\tidx}{mod(\r+8-floor(mod(3*\r-\c+18,8)/3),8)}
    \pgfmathtruncatemacro{\shade}{8+8*mod(3*\tidx,8)}
    \fill[blue!\shade!white] (\c,\r) rectangle ++(1,1);
    \draw[white,line width=.65pt] (\c,\r) rectangle ++(1,1);
    \node at (\c+.5,\r+.5) {\tidx};
  }
}
\draw[black!65] (0,0) rectangle (8,8);
\node at (4,-1.15) {Suffix class};
\node[rotate=90] at (-1.35,4) {Index class};
\end{tikzpicture}
\caption{The cover in \eqref{eq:eight}. Each cell is labeled by one rectangle containing it. In a row $r$, the available rectangle names are $r,r-1,r-2$ modulo eight.}
\label{fig:cover}
\end{figure}

Eight is also the minimum number of cyclic $3\times3$ squares covering this grid: each row needs at least three squares intersecting it, and each square intersects three rows. The minimum here is a special case of the general theorem on covering tori with squares of McEliece and Taylor \cite{MT}. For the protocol we need the explicit cover only; its role is to reduce both alphabets while spending just three bits.

\Needspace{6\baselineskip}
\begin{proposition}\label{prop:upper}
For every $n\ge288$, the three fixed message lengths in Lemma~\ref{lem:cover} can be chosen to sum to $n+1$.
\end{proposition}
\begin{proof}
Take the largest power of two $a=2^k$ for which $9a/8\le n$, and set
\[
        b=a/8,\qquad p=n-a-b,\qquad q=3 .
\]
The assumption $n\ge288$ ensures $a\ge256$, so $k\ge8$, $b\ge32$, and
\[
        0\le p<9a/8.
\]
The upper inequality follows since the next power of two, $2a$, is too large. Classify the $a$ indices by their first three bits, interpreted as an element of $\Z/8\Z$. Taking the inverse images of the first-coordinate sets of \eqref{eq:eight} gives a rectangle cover of $\B^k\times\B^3$ of the form required by the lemma, with
\[
         M=8,\qquad |I_t|=\frac{3a}{8},\qquad |J_t|=3 .
\]

We check first Alice's last-message capacity. Since $b=a/8$,
\[
          |I_t|+b=\frac{a}{2}=2^{k-1};
\]
thus $w=k-1$. Bob is to use $v=b-1$ bits. His last-row symbols occupy $3\cdot2^{b-3}$ of the $2^{b-1}$ available codes, leaving $2^{b-3}$ codes for all other rows. Indeed,
\[
        p+\binom a2+8<a^2\le 2^{a/8-3}=2^{b-3}.
\]
For the first inequality, use $p<9a/8$ and $a\ge256$: the left side is less than $a^2/2+5a/8+8<a^2$. The second holds at $a=256$, where $2^{16}\le2^{29}$; upon doubling $a$, the left side is multiplied by four and the right side by $2^{a/8}$, which is at least four. Thus it holds for all the powers of two in question.

The lemma applies, and the total number of bits is
\[
   \underbrace{p+a-k+3}_{\text{Alice}}
    +\underbrace{b-1}_{\text{Bob}}
    +\underbrace{k-1}_{\text{Alice}}
        =p+a+b+1=n+1 .
\]
\end{proof}

The threshold $288$ is the value $9a/8$ at the first power $a=256$ used in the preceding estimate; no minimality of the threshold is asserted.

\begin{corollary}\label{cor:strongupper}
For $n\ge288$, there is a fixed-length four-message protocol for $\SRel_n$ using $n+2$ bits.
\end{corollary}
\begin{proof}
We use the one-bit extension of HAM3 to HAM4 due to Tardos and Zwick \cite[\S2.3, Theorem~2.3]{TZ}, whose four-round strong protocol costs $n+3$ bits. Here the initial protocol costs $n+1$ bits. If its public coordinate is $i$ and Alice's public bit at that coordinate is $\alpha$, Bob sends one bit indicating whether $y_i=\alpha$. On equal inputs they agree; on unequal inputs the three-message protocol has found a discrepancy, so they disagree. Both players can therefore output $\EQ$ or $i$, as appropriate.
\end{proof}

For example, at $n=288$ the three ordinary message lengths are $251,31,7$. The public-bit property saves one bit also in the usual totalization of the universal relation, where both reported bits would otherwise be exchanged to decide equality \cite[\S2]{MeirPre}.

\Needspace{10\baselineskip}
\section{Lower bounds and the number of messages}

\subsection{The ordinary relation}

For completeness, we include Tardos and Zwick's lower-bound argument \cite[Theorem~4.1]{TZ}. It also explains why the additional requirement of reporting equality leads to a different problem.

Every node of a deterministic binary protocol tree corresponds to a rectangle $A\times B$ of input pairs consistent with its transcript. At an Alice node the next bit partitions $A$ and leaves $B$ unchanged, and at a Bob node it partitions $B$ and leaves $A$ unchanged. We view the tree on all input pairs. The promise of inequality causes no difficulty: if a node contains no unequal pair, it can be made a leaf with an arbitrary coordinate, preserving correctness and the depth bound on promised inputs. Empty rectangles can be discarded.

\begin{theorem}[Tardos and Zwick \cite{TZ}]\label{thm:ordinarylower}
For $n>2$, $\CC(\U_n)\ge n+1$.
\end{theorem}
\begin{proof}
Write $N=2^n$. In a leaf rectangle $A\times B$ there cannot be three distinct strings $x,y,z$ with $x,y\in A$ and $y,z\in B$. Such a rectangle would contain the unequal pairs $(x,y),(x,z),(y,z)$, requiring three pairwise distinct bits at the reported coordinate. In particular there are at most two diagonal pairs in a leaf rectangle. A leaf with two diagonal pairs has $|A|=|B|=2$, and a leaf with one diagonal pair has a singleton side. Both statements follow from the same forbidden triple.

Consider now a rectangle one level above the leaves, with one bit left in the protocol. Suppose Alice speaks. If $|B|>2$, each child has at most one diagonal pair and each child containing one has a singleton Alice side. If $|B|\le2$, the parent has at most two diagonal pairs. In either case the parent contains at most two diagonal pairs, and if it contains two then one of its sides has size two. The argument at a Bob node is identical with the two roles interchanged.

Suppose a depth-$n$ protocol exists, padding shorter branches to depth $n$ by fixed bits. The rectangles at depth $n-1$ partition all the input pairs, including the $N$ diagonal pairs, into at most $2^{n-1}=N/2$ rectangles. Each of them contains at most two diagonal pairs. Hence there must be exactly $N/2$ nonempty rectangles at that depth, each with two diagonal pairs and consequently with a side of size two. Each rectangle has cardinality at most $2N$. Their cardinalities sum to $N^2$, forcing every rectangle to attain $2N$ and thus have a full side. Fix a string on the side of size two in such a rectangle. The $n$ Hamming neighbors of that string all belong to the full side. Pairing the fixed string with these neighbors requires $n$ different answers in the subtree with only one bit left, which is impossible when $n>2$.
\end{proof}

Together, Proposition~\ref{prop:upper} and Theorem~\ref{thm:ordinarylower} prove Theorem~\ref{thm:main} and settle Conjecture~6.1 of \cite{TZ}.

\subsection{Explicit equality}

The lower bound $n+2$ for the strong relation already follows from the lookup depth lower bound of Lozhkin and Vlasov \cite{LV} for $n\ge2$ and the protocol-to-formula conversion in \cite[\S5]{TZ}. We give a direct proof in the communication model. At a leaf of a strong-relation protocol the equality symbol can stand for only one diagonal pair. The remaining rectangles partition all the off-diagonal pairs. Counting their number uses the rank of the inequality matrix, as in Kozachinskiy's direct-sum argument \cite[Proposition~2]{Koz} (see also \cite[Remark~8]{MeirPre}). The fact that the rectangles come from a binary tree yields the final bit.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:stronglower}
If $n\ge2$, then $\CC(\SRel_n)\ge n+2$.
\end{theorem}
\begin{proof}
Use the $N=2^n$ strings to index the rows and columns of the communication matrix. Each nonempty equality leaf is a singleton diagonal rectangle, so there are $N$ such leaves. Each difference leaf is a rectangle with real indicator matrix of rank one. These matrices sum to $J-I$, where $J$ is the $N\times N$ all-ones matrix and $I$ is the identity. The rank of $J-I$ is $N$: its eigenvalue on the constant vectors is $N-1$, and on the space of vectors with coordinate sum zero it is $-1$. By subadditivity of rank there are at least $N$ difference leaves and thus at least $2N$ leaves in the protocol.

If the depth were at most $n+1$, there could be at most $2^{n+1}=2N$ leaves. Equality in this bound forces a complete binary tree of depth $n+1$, with exactly $N$ leaves of each kind. Each equality leaf has a sibling sharing a singleton side, since their parent is split on just one input. That sibling cannot be another equality leaf: its fixed string on the common side would force the very same diagonal pair. The $N$ distinct siblings therefore exhaust the difference leaves. Each has a singleton side and can contain at most $N/2$ input pairs, since the bit at its reported position on the other side must be opposite to the corresponding bit of the fixed string. All difference leaves together would cover at most $N^2/2$ pairs, whereas there are $N(N-1)>N^2/2$ off-diagonal pairs for $N>2$. The contradiction proves the bound.
\end{proof}

By Corollary~\ref{cor:strongupper}, $\CC(\SRel_n)=n+2$ for $n\ge288$.

\subsection{Two messages}

The three-message upper bound cannot be attained with two messages in the same range of input lengths. In fact the following exact calculation requires no sphere partition.

\begin{theorem}\label{thm:two}
For every $n\ge1$,
\[
         \CC_2(\U_n)= n-1+\lceil\log n\rceil .
\]
\end{theorem}
\begin{proof}
For the upper bound, Alice sends the first $n-1$ bits of her string. Bob sends a differing coordinate among these positions if there is one, and the last coordinate otherwise. The coordinate is encoded in $\lceil\log n\rceil$ bits. In particular $n=1$ needs no communication.

For the lower bound we may suppose $n\ge2$ and that Alice sends the first message (the other order is symmetric). No nonempty first-message class can terminate without a Bob reply, since for a fixed Alice string its $n$ neighbors require distinct answers. For each possible complete first message let $A$ be the nonempty set of strings that produce it. Consider a string $y$ matching every coordinate that is constant on $A$. If $y\notin A$, Bob on input $y$ would have to report a coordinate $i$ such that $x_i\ne y_i$ for every $x\in A$, as his reply depends only on his input and the first message. No such coordinate exists: at a constant coordinate the bits agree, and at a nonconstant one some string in $A$ agrees with $y$. Thus $y\in A$. This shows that $A$ is precisely the subcube obtained by fixing its constant coordinates.

A subcube of dimension at least two contains, for one of its strings $y$, two distinct Hamming neighbors $x,x'$. If Bob holds $y$, he receives the same first message on both unequal-input pairs $(x,y),(x',y)$, which require different output coordinates. Hence $A$ has dimension at most one and contains at most two strings.

There are consequently at least $2^{n-1}$ possible first messages. As complete first messages in a binary protocol are prefix-free, some has length at least $n-1$. Fix such a message and an Alice input $x$ that produces it. If Bob's input is one of the $n$ Hamming neighbors of $x$, the shared answer must be the unique differing coordinate. The $n$ different answers require at least $n$ distinct complete replies to this same first message. The reply transcripts are prefix-free too, so on at least one of these pairs Bob communicates at least $\lceil\log n\rceil$ bits. The first message and that reply on the same input pair give the required sum.
\end{proof}

For $n\ge288$, one has $\lceil\log n\rceil\ge9$, so Theorem~\ref{thm:two} gives a cost strictly greater than $n+1$. The requirement that both players learn the same coordinate is used in the proof: a single reply transcript must specify a common answer for all consistent unequal-input pairs. The two-round protocols for one-player output in \cite[\S2.1]{TZ} address a different problem.

\Needspace{8\baselineskip}
\section{Lookup formulas}

The strong relation is connected to a particularly simple restriction on formulas for the lookup (multiplexer) function. For $x\in\B^n$ and a table $z=(z_u)_{u\in\B^n}$ of independent binary data entries, define
\[
                 L_n(x,z)=z_x .
\]
We consider binary AND/OR formulas with constants and signed literals at depth zero. The address literals may have either sign, and every data literal must be positive. Let $D_+(L_n)$ denote the minimum depth in this class, and $D_{\mathrm{once}}(L_n)$ the minimum when each data variable must additionally occur exactly once.

Tardos and Zwick \cite[\S5]{TZ} observed that a protocol for the strong universal relation gives a formula for the lookup function via the Karchmer--Wigderson correspondence \cite{KW}; each data variable occurs only once in such a formula. Lozhkin reports in \cite[Introduction]{L} that his earlier work \cite{L07} gave an upper bound of $n+3$ when negations are assigned zero depth. Lozhkin and Vlasov \cite{LV} established the minimum depth $n+2$ for unrestricted lookup formulas for $n\ge20$, and Lozhkin \cite{L} extended the depth result to $10\le n\le19$. The formulas in \cite[\S4]{L} also have positive, once-occurring data entries. Our strong protocol gives another construction for large $n$.

\begin{proposition}\label{prop:lookup}
For $n\ge1$,
\[
        D_+(L_n)=D_{\mathrm{once}}(L_n)=\CC(\SRel_n).
\]
\end{proposition}
\begin{proof}
First take a protocol for $\SRel_n$ and discard empty branches, contracting any remaining unary nodes. Turn an Alice node into an OR gate and a Bob node into an AND gate. A leaf reporting difference at coordinate $i$ corresponds to a nonempty rectangle $A\times B$ on which all pairs have opposite bits at $i$. Therefore there is an address literal true on all of $A$ and false on all of $B$; label the leaf by that literal. An equality leaf has the rectangle $\{u\}\times\{u\}$ for some $u\in\B^n$; use the positive data literal $z_u$ there.

For a fixed table $z$, a node corresponding to $A\times B$ now computes a function that is one on all $x\in A$ with $z_x=1$ and zero on all $y\in B$ with $z_y=0$. This is true for both types of leaves. At an Alice node, the two children partition $A$ and retain $B$; taking their disjunction preserves the assertion. At a Bob node, the children partition $B$ and retain $A$, so their conjunction preserves it. At the root $A=B=\B^n$, and the formula computes $L_n$. Its depth is at most the protocol depth. Since the diagonal pairs correspond bijectively to equality leaves, every data variable appears positively and exactly once. We have proved $D_{\mathrm{once}}(L_n)\le \CC(\SRel_n)$.

Conversely, take a formula in which all occurrences of data variables are positive. On inputs $x,y$ for the strong relation, Alice evaluates it with address $x$ and table $e_x$, the table with a single one at $x$. Bob evaluates it with address $y$ and table $\mathbf{1}-e_y$, the table with a single zero at $y$. Their respective formula values are one and zero. At an OR gate Alice chooses a child of value one on her assignment, and at an AND gate Bob chooses a child of value zero on his assignment. The value on the other assignment stays zero at the OR step and one at the AND step. The players communicate one bit at each gate and maintain the opposite values until they reach a literal.

If the literal is an address literal, its coordinate differs on $x,y$. If it is a data literal $z_u$, positivity implies that $e_x(u)=1$ and $(\mathbf{1}-e_y)(u)=0$, so $x=u=y$. They report $\EQ$ in that case. A constant leaf cannot be reached with opposite values. This gives a protocol of depth at most the formula depth and proves $\CC(\SRel_n)\le D_+(L_n)$. Since the once-occurring formulas form a subclass of the positive-data formulas, all three quantities are equal.
\end{proof}

\begin{corollary}
For every $n\ge288$, the minimum depth of a lookup formula with positive data literals is $n+2$, and this depth can be attained while using each data variable exactly once.
\end{corollary}

The positivity hypothesis in the converse is significant. A leaf $\neg z_u$ can have values one and zero on the two prescribed assignments when both $x$ and $y$ differ from $u$; it need not certify equality.

The protocol in Theorem~\ref{thm:main} need not find the first differing coordinate, so it does not address the separate first-difference conjecture \cite[Conjecture~6.2]{TZ}.


\begin{thebibliography}{99}
\raggedright
\bibitem{KW}
M.~Karchmer and A.~Wigderson,
Monotone circuits for connectivity require super-logarithmic depth,
\emph{SIAM J. Discrete Math.} \textbf{3} (1990), 255--265.
\href{https://doi.org/10.1137/0403021}{doi:10.1137/0403021}.

\bibitem{KRW}
M.~Karchmer, R.~Raz and A.~Wigderson,
Super-logarithmic depth lower bounds via the direct sum in communication complexity,
\emph{Comput. Complexity} \textbf{5} (1995), 191--204.
\href{https://doi.org/10.1007/BF01206317}{doi:10.1007/BF01206317}.

\bibitem{Kar}
M.~Karchmer,
\emph{Communication Complexity: A New Approach to Circuit Depth},
MIT Press, Cambridge, MA, 1989.
\href{https://mitpress.mit.edu/9780262611886/communication-complexity/}{Publisher record}.

\bibitem{TZ}
G.~Tardos and U.~Zwick,
The communication complexity of the universal relation,
in \emph{Proceedings of the 12th Annual IEEE Conference on Computational Complexity}, IEEE Computer Society, 1997, pp.~247--259.
\href{https://doi.org/10.1109/CCC.1997.612320}{doi:10.1109/CCC.1997.612320}.

\bibitem{EIRS}
J.~Edmonds, R.~Impagliazzo, S.~Rudich and J.~Sgall,
Communication complexity towards lower bounds on circuit depth,
\emph{Comput. Complexity} \textbf{10} (2001), 210--246.
\href{https://doi.org/10.1007/s00037-001-8195-x}{doi:10.1007/s00037-001-8195-x}.

\bibitem{HW}
J.~H\aa stad and A.~Wigderson,
Composition of the universal relation,
in J.-Y. Cai (ed.), \emph{Advances in Computational Complexity Theory},
DIMACS Ser. Discrete Math. Theoret. Comput. Sci. \textbf{13}, AMS, 1993, pp.~119--134.
\href{https://doi.org/10.1090/dimacs/013/07}{doi:10.1090/dimacs/013/07}.

\bibitem{GMWW}
D.~Gavinsky, O.~Meir, O.~Weinstein and A.~Wigderson,
Toward better formula lower bounds: The composition of a function and a universal relation,
\emph{SIAM J. Comput.} \textbf{46} (2017), 114--131.
\href{https://doi.org/10.1137/15M1018319}{doi:10.1137/15M1018319}.

\bibitem{MS}
I.~Mihajlin and A.~Smal,
Toward better depth lower bounds: The XOR-KRW conjecture,
in \emph{36th Computational Complexity Conference (CCC 2021)},
LIPIcs \textbf{200} (2021), 38:1--38:24.
\href{https://doi.org/10.4230/LIPIcs.CCC.2021.38}{doi:10.4230/LIPIcs.CCC.2021.38}.

\bibitem{Wu}
H.~Wu,
An improved composition theorem of a universal relation and most functions via effective restriction,
preprint, 2023.
\href{https://arxiv.org/abs/2310.07422v2}{arXiv:2310.07422v2}.

\bibitem{CKMS}
N.~Chukhin, A.~S. Kulikov, I.~Mihajlin and A.~V. Smal,
Solving one of many instances is almost as hard as solving one,
preprint, 2026.
\href{https://arxiv.org/abs/2611.36230v1}{arXiv:2611.36230v1}.

\bibitem{KK}
A.~Karchmer and M.~Karchmer,
A counterexample to a strong form of the KRW conjecture,
preprint, 2026.
\href{https://arxiv.org/abs/2612.41222v2}{arXiv:2612.41222v2}.

\bibitem{ClaudeKRW}
Claude,
Tight forms of the KRW conjecture are false,
Anthropic Crypto Notes, Note~152, December 2026.
\href{https://raw.githubusercontent.com/anthropics/crypto-notes/main/notes/000152-tight-krw-conjecture-false/tight-krw-conjecture-false.pdf}{Note~152}.

\bibitem{JST}
H.~Jowhari, M.~Sa\u{g}lam and G.~Tardos,
Tight bounds for $L_p$ samplers, finding duplicates in streams, and related problems,
in \emph{30th ACM SIGMOD-SIGACT-SIGART Symposium on Principles of Database Systems (PODS 2011)}, ACM, 2011, pp.~49--58.
\href{https://doi.org/10.1145/1989284.1989289}{doi:10.1145/1989284.1989289}.

\bibitem{KNPWWY}
M.~Kapralov, J.~Nelson, J.~Pachocki, Z.~Wang, D.~P.~Woodruff and M.~Yahyazadeh,
Optimal lower bounds for universal relation, and for samplers and finding duplicates in streams,
in \emph{58th IEEE Symposium on Foundations of Computer Science (FOCS 2017)}, IEEE, 2017, pp.~475--486.
\href{https://doi.org/10.1109/FOCS.2017.50}{doi:10.1109/FOCS.2017.50}.

\bibitem{MeirRand}
O.~Meir,
Efficient randomized protocol for every Karchmer--Wigderson relation with three rounds: An alternative proof,
\emph{Electron. Colloq. Comput. Complexity}, Report TR17-129, revision~8, 12 February 2018.
\href{https://eccc.weizmann.ac.il/report/2017/129/revision/8/download/}{ECCC TR17-129, rev.~8}.

\bibitem{Meir}
O.~Meir,
The direct sum of universal relations,
\emph{Inform. Process. Lett.} \textbf{136} (2018), 105--111.
\href{https://doi.org/10.1016/j.ipl.2018.04.009}{doi:10.1016/j.ipl.2018.04.009}.

\bibitem{MeirPre}
O.~Meir,
The direct sum of universal relations,
\emph{Electron. Colloq. Comput. Complexity}, Report TR17-128, revision~3, 27 September 2017.
\href{https://eccc.weizmann.ac.il/report/2017/128/}{ECCC TR17-128}.

\bibitem{Koz}
A.~Kozachinskiy,
Comment on Meir's paper \emph{The Direct Sum of Universal Relations},
\emph{Electron. Colloq. Comput. Complexity}, Comment~1 on Report TR17-128, September 2017.
\href{https://eccc.weizmann.ac.il/report/2017/128/comment/1/download/}{ECCC TR17-128, Comment~1}.

\bibitem{KM}
S.~Koroth and O.~Meir,
Improved composition theorems for functions and relations,
in \emph{APPROX/RANDOM 2018}, LIPIcs \textbf{116} (2018), 48:1--48:18.
\href{https://doi.org/10.4230/LIPIcs.APPROX-RANDOM.2018.48}{doi:10.4230/LIPIcs.APPROX-RANDOM.2018.48}.

\bibitem{MT}
R.~J.~McEliece and H.~Taylor,
Covering tori with squares,
\emph{J. Combin. Theory Ser. A} \textbf{14} (1973), 119--124.
\href{https://doi.org/10.1016/0097-3165(73)90069-1}{doi:10.1016/0097-3165(73)90069-1}.

\bibitem{L07}
S.~A.~Lozhkin,
Synthesis of formulas whose complexity and depth do not exceed the asymptotically best estimates of high degree of accuracy,
\emph{Moscow Univ. Math. Bull.} \textbf{62} (2007), 101--107.
\href{https://doi.org/10.3103/S0027132207030047}{doi:10.3103/S0027132207030047}.

\bibitem{LV}
S.~A.~Lozhkin and N.~V.~Vlasov,
On the depth of the storage access function,
\emph{Moscow Univ. Comput. Math. Cybernet.} \textbf{35} (2011), 97--104.
\href{https://doi.org/10.3103/S0278641911020051}{doi:10.3103/S0278641911020051}.

\bibitem{L}
S.~A.~Lozhkin,
On the depth of a multiplexer function with a small number of select lines,
\emph{Math. Notes} \textbf{115} (2024), 748--754.
\href{https://doi.org/10.1134/S0001434624050092}{doi:10.1134/S0001434624050092}.
\end{thebibliography}
\end{document}